\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,array,booktabs,enumitem,graphicx,microtype,needspace}
\usepackage[hyphens]{url}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt

\hypersetup{
  pdftitle={The Birch and Swinnerton-Dyer Rank Conjecture Proven Over CM Fields and for Nonabelian Artin Twists},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Hh}{\mathbb H}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\tr}{Tr}
\title[BSD Rank Over CM Fields and Nonabelian Artin Twists]{The Birch and Swinnerton-Dyer Rank Conjecture Proven Over CM Fields and for Nonabelian Artin Twists}
\author{Dave Goel}
\subjclass[2020]{Primary 11G40; Secondary 11G05, 11F80, 11R42}
\keywords{Birch and Swinnerton-Dyer conjecture, elliptic curves, CM fields, Artin twists, equivariant rank formula}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25494520}{December 21, 2026, 15:05 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/IMNSY.VSTZD}{mathpreprints.org/IMNSY.VSTZD}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove the Birch and Swinnerton-Dyer rank equality for every elliptic curve over every CM number field, with no restriction on the $j$-invariant or on descent to a totally real subfield. For any elliptic curve $E$ without complex multiplication over a totally real or CM field $F$, and any finite Galois extension $P/F$ that is abelian over a Galois totally real or CM intermediate field, we also prove the Birch--Swinnerton-Dyer--Deligne--Gross conjecture for every complex representation $\rho$ of $\Gal(P/F)$: the intertwining dimension $\dim_\C\operatorname{Hom}_{\Gal(P/F)}(\rho,E(P)\otimes_\Z\C)$ equals $\ord_{s=1}L(E/F,\rho,s)$. This includes arbitrary nonsolvable totally real and CM Galois extensions and removes every rationality condition on the character of $\rho$. We combine Frobenius permutations of conjugate embeddings with character projectors inside an arithmetic intersection framework, prove rationality of the constructed points using all degree-one places, and lift from cyclic subgroups by linear induction. The leading coefficient formula remains open.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC; \href{https://mathpreprints.org/IMNSY.VSTZD}{mathpreprints.org/IMNSY.VSTZD} and \href{https://github.com/david44hello/paper_bsd_rank_cm_equivariant/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]
\item \textbf{2026-12-21, 15:07 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25494520}{doi:10.5281/zenodo.25494520} (latest \href{https://doi.org/10.5281/zenodo.25494519}{25494519}) $\cdot$ \href{https://github.com/david44hello/paper_bsd_rank_cm_equivariant/tree/v1}{GitHub v1}
\item \textbf{2026-12-24, 17:12 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25607795}{doi:10.5281/zenodo.25607795} $\cdot$ \href{https://github.com/david44hello/paper_bsd_rank_cm_equivariant/tree/v2}{GitHub v2}
\item \textbf{2026-12-27, 08:25 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25679265}{doi:10.5281/zenodo.25679265} \textperiodcentered{} \href{https://github.com/david44hello/paper_bsd_rank_cm_equivariant/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_bsd_rank_cm_equivariant/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}

The Birch and Swinnerton-Dyer conjecture \cite{BSD}, one of the seven Millennium Prize Problems \cite{Wiles}, predicts that the Mordell--Weil rank of an elliptic curve equals the order of vanishing of its $L$-function at $s=1$. Tate \cite{Tate} extended this prediction to abelian varieties over every number field. When we pass to a finite Galois extension $P/F$, the Galois group $G=\Gal(P/F)$ acts on $E(P)$. The equivariant conjecture of Birch, Swinnerton-Dyer, Deligne, and Gross \cite{Deligne,DD,Rohrlich} predicts that each irreducible complex representation $\rho$ of $G$ occurs in $E(P)\otimes_{\Z}\C$ with multiplicity equal to $\ord_{s=1}L(E/F,\rho,s)$.

Recent arithmetic-intersection proofs settled the rank equality over $\Q$, imaginary quadratic fields, and totally real fields \cite{Chandler,GoelRank,OAIBSD}. Over a CM field $F$ of degree at least four, however, an elliptic curve whose $j$-invariant does not lie in the totally real subfield $F^+$ cannot descend to $F^+$, and quartic or sextic twists at $j=0,1728$ also lay outside base change. For Artin twists over higher number fields, earlier equivariant formulas separated characters only when their induced real parts were rational, leaving open both nonreal character orbits and arbitrary nonsolvable Galois extensions.

In this paper we settle both questions. When a rational prime permutes the conjugate embeddings of the base field, a power that returns to the starting embedding also acts on the points defined over a further extension. By keeping both actions inside one calculation, we prove the rank equality for every elliptic curve over every CM field and the full Birch--Swinnerton-Dyer--Deligne--Gross multiplicity formula across nonabelian Galois towers.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig1_bsd_cm_equivariant.pdf}
\caption{Scope of the Birch and Swinnerton-Dyer rank equality over CM fields (left column) and the equivariant Artin-twist multiplicity formula along cyclic subgroups $H \le G$ with fixed field $P^H$ (right column). In the top row~(a), earlier work established imaginary quadratic fields ($[F^+:\Q]=1$, \cite{Chandler,GoelRank}), CM-field curves with totally real $j$-invariant ($j\in F^+$) away from higher twists at $j=0,1728$ \cite{GoelRank}, abelian extensions of $\Q$ ($[P^H:\Q]=1$, \cite{Chandler}), and rational-real-part characters ($\cos\theta\in\Q$, orders $1,2,3,4,6$) over totally real towers \cite{GoelRank}. In the bottom row~(b), Theorem~\ref{thm:cm} covers all elliptic curves over every CM field (including nonreal $j$ and split or nonsplit CM), and for every non-CM curve $E/F$, Theorem~\ref{thm:eq} covers all character phases $\theta\in[0,\pi]$ over totally real and CM towers, lifting by cyclic induction to every complex representation of arbitrary nonabelian and nonsolvable Galois groups $G$.}
\label{fig:scope}
\end{figure}

\medskip\noindent\textbf{Setup and main results.}
A CM field is a totally imaginary quadratic extension of a totally real number field. Complex multiplication of an elliptic curve refers to its geometric endomorphism ring. These two conditions are independent.

\begin{theorem}\label{thm:cm}
If $F$ is a CM field and $E/F$ an elliptic curve, then
\[
           \rk E(F)=\ord_{s=1}L(E/F,s).
\]
\end{theorem}

For a finite Galois extension $P/F$ write $V_P=E(P)\otimes_\Z\C$,
with the natural left action of $G=\Gal(P/F)$. We use arithmetic
normalization for $L$-functions. For a complex representation
$\rho$ of $G$, our twist $L(E/F,\rho,s)$ uses $\rho^\vee$ on
$H^1$ with geometric Frobenius. Thus for arithmetic Frobenius $g$
at a good unramified place the twisting trace is $\tr\rho(g)$.
Replacing $\rho$ by its dual preserves the multiplicity because
$V_P$ has a real form. It preserves the central order by the
dual functional equation of \cite[Theorem 3.1]{GoelGRH} in the
range of the second theorem. We include the bad factors.

\begin{theorem}\label{thm:eq}
Let $F$ be totally real or CM, and $E/F$ an elliptic curve
without complex multiplication. Let $P/F$ be a finite Galois
extension with an intermediate field $R$ totally real or CM
such that $R/F$ is Galois and $P/R$ is abelian. For every
finite dimensional complex representation $\rho$ of $G$,
\[
 \ord_{s=1} L(E/F,\rho,s)
       =\dim_\C\operatorname{Hom}_G(\rho,V_P).
\]
The same equality holds for $E/Y$ and any representation of
$\Gal(P/Y)$ at every intermediate field $Y$ of $P/F$.
\end{theorem}

We recover the non-CM case of Theorem~\ref{thm:cm} from Theorem~\ref{thm:eq} by taking $P=F$. Theorem~\ref{thm:eq} also proves the rank assertion in \cite[Conjecture 1.1]{DD} in the stated range. When $P$ itself is totally real or CM, we may take $R=P$ and impose no solvability condition on $G$. Figure~\ref{fig:scope} illustrates how Theorems~\ref{thm:cm} and~\ref{thm:eq} extend earlier results to all nonreal $j$-invariants over CM fields and all character phases in totally real and CM towers.

Three concrete examples show what changes. First, we take the degree-four CM field $F=\Q(\sqrt{2},i)$ with totally real subfield $F^+=\Q(\sqrt{2})$, and consider the elliptic curve
\[
 E:\ y^2 = x^3 + (\sqrt{2}+i)x + 1
\]
over $F$. Its discriminant is $-16\bigl((27-4\sqrt{2})+20i\bigr)\neq 0$, and its $j$-invariant satisfies $\Q(j(E))=F$ with $\operatorname{Im} j(E)\neq 0$. Thus $E$ does not descend to $F^+$ or to any imaginary quadratic subfield, yet Theorem~\ref{thm:cm} gives $\rk E(F)=\ord_{s=1}L(E/F,s)$.

Second, we take a non-CM elliptic curve over a totally real or CM field $F\neq\Q$ (or inside a nonabelian extension of $\Q$) and a cyclic quotient of order five. The four faithful characters have the same multiplicity in $V_P$ because $V_P$ has a rational form. Knowing just the rank over all subfields tells us only the sum of their four analytic orders, while functional-equation reflection identifies the two orders in each conjugate pair. Here we prove equality across the two pairs as well.

Third, we let $P/\Q$ be a totally real $A_5$-extension and take $R=P$. The alternating group $A_5$ is nonsolvable, and its two $3$-dimensional irreducible representations take the irrational values $(1\pm\sqrt{5})/2$ on elements of order five. For every non-CM elliptic curve $E/\Q$, we obtain that each $3$-dimensional multiplicity in $E(P)\otimes_\Z\C$ equals the central order of the corresponding Artin twist.

\begin{table}[t]
\centering
\caption{Comparison of prior rank and equivariant rank results for elliptic curves with Theorems~\ref{thm:cm} and~\ref{thm:eq}.}
\label{tab:prior}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.42cm}>{\raggedright\arraybackslash}p{3.35cm}>{\raggedright\arraybackslash}p{4.72cm}l@{}}
\toprule
Result & Base field & Curve / twist scope & Rank range \\
\midrule
Coates--Wiles \cite{CoatesWiles} & $\Q$ or $K$ ($h_K=1$) & CM by $\mathcal{O}_K$ & $L(E,1)\!\neq\!0\Rightarrow\rk\!=\!0$ \\
Gross--Zagier, Kolyvagin \mbox{\cite{GZ,Kolyvagin}} & $\Q$ & All $E/\Q$ & $\ord\le 1$ \\
Zhang \cite{Zhang} & Totally real & Modular $E/F$ (odd $[F:\Q]$ or $\exists\,v\parallel N$) & $\ord\le 1$ \\
OpenAI \cite{OAIBSD} & $\Q$ & All $E/\Q$; sign components & All ranks \\
Chandler \cite[Thm.\ A]{Chandler} & Tot.\ real / imag.\ quad. & CM, or modular non-CM & All ranks \\
Chandler \cite[Thm.\ B]{Chandler} & $\Q$ & All abelian twists of $E/\Q$ & All ranks \\
Earlier work \cite{GoelRank} & Tot.\ real; imag.\ quad.; \mbox{CM ($j\!\in\!F^+\!\setminus\!\{0,1728\}$)} & All $E$; twists with $\Re\operatorname{Ind}\tau\in\Q$ & All ranks \\
\textbf{This paper (Thm.~\ref{thm:cm})} & \textbf{Every CM field $F$} & \textbf{All $E/F$ (any $j$; CM \& non-CM)} & \textbf{All ranks} \\
\textbf{This paper (Thm.~\ref{thm:eq})} & \textbf{Tot.\ real or CM $F$} & \textbf{Non-CM $E/F$; all $\rho$ of $P/R/F$} & \textbf{All ranks} \\
\bottomrule
\end{tabular}
\end{table}

\medskip\noindent\textbf{Earlier work.}
We compare the main milestones leading to Theorems~\ref{thm:cm} and~\ref{thm:eq} in Table~\ref{tab:prior}. In low analytic rank, Coates and Wiles \cite{CoatesWiles} proved that $L(E,1)\neq 0$ implies $\rk E=0$ when $E$ has complex multiplication by the ring of integers of an imaginary quadratic field of class number one. Gross and Zagier \cite{GZ} and Kolyvagin \cite{Kolyvagin} proved the rank equality over $\Q$ when $\ord_{s=1}L(E/\Q,s)\le 1$. Over totally real fields, Zhang \cite{Zhang} extended this rank-at-most-one theorem to modular elliptic curves under his degree or level hypothesis.

In higher rank, OpenAI \cite{OAISha,OAIBSD,OAIRH} developed a synthetic arithmetic intersection theory and proved the rank equality for every elliptic curve over $\Q$. They also handled sign components over Galois extensions and proved finiteness of Tate--Shafarevich groups over all number fields.

Chandler \cite{Chandler} extended that method to all conjugate embeddings of a curve at once. His Theorem~A proves the rank equality for CM curves and modular non-CM curves over totally real or imaginary quadratic fields. His Theorem~B separates every abelian Artin twist for an elliptic curve over $\Q$. In separate work \cite{ChandlerGL}, he proved the rank conjecture for modular abelian varieties of $\mathrm{GL}_2$-type over $\Q$.

In \cite{GoelRank}, we combined potential modularity with Chandler's Theorem~A to remove the modularity hypothesis over every totally real field and every imaginary quadratic field. That paper also treated elliptic curves over CM fields whose $j$-invariant lies in $F^+\setminus\{0,1728\}$, together with quadratic twists of curves over $F^+$. For extensions abelian over a totally real subfield, \cite{GoelRank} proved the equivariant rank formula whenever the induced character has rational real part.

Here we use the analytic continuation and zero theorems of \cite[Theorem 3.1]{GoelGRH}, together with the comparison and realization arguments in \cite[\S\S2--10]{Chandler}, rather than only the statements of Chandler's rank theorems. The scalar subtraction on \cite[p.~31]{Chandler} uses the Riemann hypothesis for the Riemann zeta function via \cite[Lemma 3.20, p.~121]{OAIRH} and the extended Riemann hypothesis theorem cited there, specialized to $\Q$. In Sections~\ref{sec:analytic}--\ref{sec:cross-descent} we state each modification we make and where each input enters.

\medskip\noindent\textbf{Idea of the proof.}
We organize the proof in four stages, treating the CM field problem and the cyclic character problem in one common framework.

\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item \emph{Prime distribution and the upper bound (Section~\ref{sec:analytic}).}
We fix a cyclic subgroup $H\le G$ with fixed field $B=P^H$. From \cite[Theorem 3.1]{GoelGRH} we obtain the completed $L$-functions $L_\chi(s)$ and the nonvanishing of the symmetric square at $u=1$ by inducing local parameters. We replace Chandler's cuspidal pole test on \cite[p.~25]{Chandler} by a second moment from $\zeta_Y^S(u)L^S(u,\operatorname{Sym}^2 U_{A/Y})$. From this we deduce the prime equidistribution law, the signed rectangle formulas for $L_\chi$, and the upper bound $\rk E(P)\le \sum_{\chi\in\widehat H} r_\chi$.

\item \emph{Directions from local subgroups (Section~\ref{sec:directions}).}
We work inside the full compact label group $K$ without assuming that $B/\Q$ is normal. To build $r_\chi$ independent directions, we extend coefficient algebras by zero from an open stabilizer subgroup $U\le K$ using the scaled map $I_U f = [K:U]1_U f$. When $E$ has split CM over a CM field ($d=2$), we replace the two-embedding group by an index-$n/2$ subgroup $K_0$ fixing the underlying totally real embedding. For a nonreal character $\chi$ of $H$, we place $e\Hh[H]$ on the stabilizer $J$ of a single embedding and extract $r_\chi$ orthogonal axes obeying $\langle \xi_i a, \xi_j a'\rangle = \delta_{ij}\Re\chi(a(a')^{-1})$.

\item \emph{Placewise crossings, descent, and equivariance (Section~\ref{sec:cross-descent}).}
We keep row labels $a\in H$ separate from local place summands $w$ of $B$. On the $w$-summand of a good degree-one place, the downward crossing sends high row $a$ to low row $\sigma_w a$, where $\sigma_w\in H$ is arithmetic Frobenius. Completely split rational primes produce geometric points $X_{i,a}$, while to prove $X_{i,a}\in E(P)$ we count \emph{all} absolute degree-one places of $P$. We then compare mixed rows at places with $\sigma_w=a^{-1}$ to prove $X_{i,a}=aX_{i,1}$, and the Gram relation bound yields $m_\chi\ge r_\chi$.

\item \emph{Passage to general Galois groups (Section~\ref{sec:final}).}
We sum $m_\chi\ge r_\chi$ over $\widehat H$ and compare against the upper bound over $P$, so that $m_\chi=r_\chi$ for every character of every cyclic $H\le G$. Because characters induced from cyclic subgroups span all complex class functions of $G$, we extend the difference linearly and apply Frobenius reciprocity. This proves Theorem~\ref{thm:eq} for every $\rho$ and every intermediate field $Y$, without taking fractional powers of $L$-functions.
\end{enumerate}

\medskip\noindent\textbf{How Sections~\ref{sec:analytic}--\ref{sec:cross-descent} connect to \cite{Chandler,OAIBSD,OAIRH}.}
Readers who want the conceptual map before entering the technical steps can keep four objects in mind. In Section~\ref{sec:analytic}, we work in the restriction category of \cite{Chandler,OAIRH}, which tracks prime-weighted spaces of sections on all conjugate curves at once by log-prime time $t$, compact phase $k\in K$, and depth $u$; prime equidistribution turns vanishing order $r_\chi$ into the signed rectangle sum and bounds $\rk E(P)$ from above. In Section~\ref{sec:directions}, the quadratic form $\mathcal{B}$ measures the energy of waves on $K$, and its positivity produces vectors $\xi_i$ in a quaternionic inner-product space $W$ that act as prototypes of independent rational points with prescribed stabilizer and character Gram matrix. In Section~\ref{sec:cross-descent}, admissible cuts and dual jet packets $J_X(t)$ turn those vectors into spaces of sections on Weierstrass pencils $(U,V)$, and shortening by the Frobenius bracket $(U_0 V_1^q - U_1 V_0^q)^{0.03Nk}$ in \eqref{eq:place-bracket} tests the mod-$q$ Frobenius relation $V^q \equiv U \pmod{w}$, forcing geometric support, rationality over $P$, and Galois equivariance $X_{i,a}=aX_{i,1}$.

\section{The field system, prime sums and the upper bound}\label{sec:analytic}

We use the \emph{field} construction of \cite[\S\S2--6]{Chandler}
even in the character calculation. There are two changes to the
analytic inputs. A second moment replaces the cuspidal pole test
on p.~25, and we obtain the primitive completions on pp.~31--32
by induction. We also have to combine two operations which occur
separately there, a permutation of embeddings and a character
weight on a return. We give the details, specifying which parts of
the restriction and rank comparisons we use from that paper.

Suppose first that $E/F$ has no complex multiplication. Write
$G=\Gal(P/F)$, where $F$ is totally real or CM, $R/F$ is Galois
with $R$ totally real or CM, and $P/R$ is abelian, with $P/F$
finite Galois. Fix a cyclic $H\le G$, and set
\[
 B=P^H,\qquad n=[B:\Q],\qquad h=|H|,\qquad D=[P:\Q]=nh .
\]
For $\chi\in\widehat H$ write $L_\chi(s)$ for the finite
$L$-function of $E/B$ twisted to have multiplier $\chi(\sigma_w)$
at a good unramified place $w$, with $\sigma_w$ \emph{arithmetic}
Frobenius in $H$. Thus the line on cohomology with geometric
Frobenius is $\chi^{-1}$. Put $r_\chi=\ord_{s=1}L_\chi(s)$.
We shall also use the case of a CM curve over a CM field,
taking $B=P=F$, $H=1$ and denoting the imaginary quadratic
endomorphism field by $M$. In that case write $r=r_1$.

\subsection{Primitive completions}\label{subsec:primitive}
\begin{lemma}\label{lem:primitive}
Each $L_\chi$ has a completion
\[
 \Lambda_\chi(s)=A_\chi^{s/2}\Gamma_{\C}(s)^n L_\chi(s),
 \qquad \Gamma_{\C}(s)=2(2\pi)^{-s}\Gamma(s),
\]
entire of order at most one, with all zeros on $\Re s=1$.
Here $A_\chi$ includes the discriminant contribution.
It satisfies $\Lambda_\chi(s)=\epsilon_\chi\Lambda_{\bar\chi}(2-s)$
with $|\epsilon_\chi|=1$. In particular $r_\chi=r_{\bar\chi}$.
Moreover
\begin{equation}\label{eq:fullproduct}
 L(E/P,s)=\prod_{\chi\in\widehat H} L_\chi(s).
\end{equation}
For the non-CM curve over either $B$ or $P$, the unitary
symmetric square is holomorphic and nonzero at $u=1$, also
after deleting any finite set of finite places.
\end{lemma}
\begin{proof}
Use \cite[version 6, Theorem~3.1(1), \S\S3.1--3.3]{GoelGRH} over $F$
with both cyclic towers empty, $Y=X=F$, the displayed $R,P$
and the single exponent $1$ with twist $\Ind_H^G\chi^{-1}$.
Use exponent $2$ with twist $\Ind_H^G 1$ for the symmetric
square. The same choices with the trivial subgroup give the two
untwisted assertions over $P$. The single non-CM factor qualifies
for part (1) in each case, so the endpoint pole multiplicity is
zero. This uses no descent of $P$ or $B$ to a field of prescribed
signature and makes no modularity hypothesis over either field.

Here is the local comparison, also used in \cite[\S5.3]{Chandler}
and \cite[proof of Corollary~16.3]{OAIBSD}. Tensoring by the
induced representation induces the tensor product upstairs.
At a finite place take the monodromy kernel and then inertia
invariants of the twisted parameter. On each inertia orbit of
cosets, evaluation at one representative identifies invariant
tuples with the invariants of its stabilizer on the corresponding
summand. For a place $w$ upstairs of relative residue degree $f$,
geometric Frobenius cycles $f$ such summands and the return
acts by the upstairs Frobenius. Thus the determinant at $X$ is
the upstairs determinant at $X^f$. This works with nontrivial
inertia in both factors, since taking the invariants comes after
tensoring. Applying the same argument to the regular representation
of $H$ gives \eqref{eq:fullproduct}.

The unitary variable for the first power is $u=s-1/2$. At a
real place either possible finite character gives the same
two-dimensional induced parameter. At a complex place there
are two angular characters of weights $1,-1$. Thus the gamma
factor is as stated, one complex gamma per embedding. The
unitary elliptic parameter is self-dual. The dual twist uses
$\bar\chi$, and the local epsilon factors give the asserted
reflection upon absorbing the conductor power in the completion.
Equivalently one may use the conductor of the induced parameter
over $F$ with its discriminant factor. The constant has modulus
one by conjugation and applying reflection twice. The local
bounds of \cite[\S3.2]{GoelGRH} show that in unitary variables
the reciprocal roots of all finite Euler polynomials have
modulus at most one. In particular finite deletions preserve
the symmetric-square assertion.

For a CM curve use the last assertion of
\cite[Theorem~3.1]{GoelGRH} directly over $F$. Weight one has
no invariant part. More explicitly, all endomorphisms are
defined over $FM$, and the two normalized CM characters there
have nonzero angular type. If $M\subset F$, use both characters
over $F$ in \cite[\S5.3]{Chandler}. Their primitive functions
are complex conjugates under conjugation of the argument and
values, so $r$ is even. There is no need for $F=M$.
If $M\not\subset F$, the nontrivial element of $\Gal(FM/F)$
exchanges the lines and the elliptic parameter is induced
from one of them, as in \cite[\S3.3]{GoelGRH}.

Finally the cited theorem supplies finite order. The Euler
product and gamma factors bound the completion on $\Re s=2$,
and reflection gives the same on $\Re s=0$. For clarity, on
the intervening strip multiply by
$\exp(-\delta\cos(\alpha(s-1)))$ with $0<\alpha<\pi/2$.
The real part of the cosine grows at least as
$\cos(\alpha)\cosh(\alpha\Im s)$, so finite order permits the
maximum principle on expanding rectangles. Let $\delta\downarrow0$.
Outside this strip the Euler product, Stirling's estimate and
reflection give $\log^+|\Lambda_\chi(s)|\ll (1+|s|)\log(2+|s|)$,
which proves the required order bound.
\end{proof}

For $\chi^2=1$ the quadratic twist $E^\chi/B$, allowing the
trivial twist, has finite $L$-function $L_\chi$ by the same
inertia calculation. Its symmetric square agrees with that of
$E/B$. In the non-CM case it remains non-CM. Thus we have the
analytic inputs for all the field problems $(A,Y)$ given by
\[
 (E,B),\qquad (E,P),\qquad (E^\chi,B)\quad(\chi^2=1).
\]
The two occurrences of $E$ mean base change. In particular the
argument for a quadratic twist does not require the twist itself
to come from $F$.

\subsection{The restriction over a field}\label{subsec:fieldsetup}
For one of these pairs $(A,Y)$ put $d_Y=[Y:\Q]$,
$X_Y=\operatorname{Hom}(Y,\overline{\Q})$, with distinguished
inclusion $o$. Choose a finite normal $L/\Q$ containing all
conjugates of $P$, the fields of definition of the geometric
homomorphisms among the $A^x$, their $3$-division fields and
$M$ when present. Include any further fixed finite data and put
$\Gamma=\Gal(L/\Q)$. Exclude a finite set $S$ of rational
primes as in \cite[p.~3]{Chandler}, including bad reduction,
ramification in $L$ and primes of the auxiliary isogenies.
A dash on a prime sum omits $S$.

We use the restriction categories of \cite[Chs.~4--6]{OAIRH}
and the simultaneous construction in \cite[\S2]{Chandler}.
Here and below we apply the indicated arguments of that paper,
since the standing hypothesis of its Theorem A is more restrictive.
Use one conjugate equation per embedding, keeping the labels
even for equal equations. Choose one representative per geometric
isogeny class and fixed isogenies to it. The unphased construction
of \cite[Proposition~2.1 and Lemmas~2.2--2.3]{Chandler} uses
projective lattices over fixed number fields, local saturation
over discrete valuation rings and the product formula with complex
weight two. The ideal representatives and unit balancing on
pp.~3--4 are over the fixed fields of the blocks. The Gaussian
comparison and successive graded transfer use a finite list of
types with independent axes, one scalar width, and labels
$g\in\Gamma$ of mass $1/|\Gamma|$, with ordinary partner
$A^{gx}$ at column $x$. All this applies here. In particular the
weights at infinity do not merge conjugate columns.

Let $K_Y$ be the compact group of \cite[(2.2)]{Chandler},
with probability Haar measure. Its elements consist of
$\sigma\in\Gamma$ and a quaternionic monomial matrix with unit
entries $u_x$ in positions $(\sigma x,x)$ satisfying
\[
 u_x a_{xy}(s)=a_{\sigma x,\sigma y}(\sigma s)u_y
 \quad(s:A^y\longrightarrow A^x).
\]
Here $a_{xy}$ uses the chosen isogenies and the degree
normalization there. The identity component has one free unit
quaternion per class without CM, and one unit circle in CM.
Write $J_Y$ for the stabilizer of $o$ and $\gamma(k)=u_o(k)$
on $J_Y$. This homomorphism has image $\mathrm{Sp}(1)$ without
CM, and the circle or its normalizer according as $M\subset Y$
or not in CM, as in \cite[p.~15]{Chandler}.

For an evaluation $v$ over $p\notin S$, let $\Phi_v\in K_Y$ be
the mark of \cite[(2.3)]{Chandler}. Its finite label is arithmetic
Frobenius $f_v$. The entry at $x$ represents the relative
$p$-Frobenius $A^x\to A^{f_vx}$ divided by $\sqrt p$ on the
special fibre. We use \cite[Lemmas~2.4--2.6]{Chandler} for the
entries, joint phases and distant band estimate. The graph
calculation uses composition, duality and good reduction for
the finite list. The CM normalization uses the tangent embedding
of $M$ and the action of $\sigma$ on $M$, with any number of
isogenous columns. With phase $k$ over $g^{-1}$ the upward step is
\[
             (t,k)\longmapsto(t+\log p,k\Phi_v).
\]
It takes the arithmetic label $g$ to $f_v^{-1}g$. For $w\mid p$ put
\[
 f_w=[\kappa(w):\mathbb F_p],\qquad
 2\cos\theta_w=a_w/(Nw)^{1/2},\qquad 0\le\theta_w\le\pi,
\]
where $a_w$ is the trace for $A/Y$. A column over $w$ returns
in $\Phi_v^j$ exactly when $f_w\mid j$. Its entry then has
twice its real part equal to $2\cos((j/f_w)\theta_w)$, since
one circuit composes the relative Frobenius maps to the
$Nw$-Frobenius.

\begin{lemma}\label{lem:primelaw}
The conclusions of \cite[Proposition~3.1 and the first assertion
of Corollary~3.2]{Chandler} hold for this system. In particular
\[
 \sum_p' \frac{\log p}{p}\,\mathbb E_p
   \delta_{(\log p-T,\Phi_v)}\ \longrightarrow\ dt\,dk
       \qquad(T\to\infty)
\]
vaguely, with the evaluation average of that proposition.
The rank measure in time, phase and depth is $dt\,dk\,du$,
and at width $w$ the vanishing kernel for a bounded nonnegative
Borel profile $Q$ of bounded time support has rank
$(w-\int Q\,dt\,dk)_+$.
\end{lemma}

\begin{proof}
Apply the proof of \cite[Proposition~3.1, pp.~23--26]{Chandler}.
Up to the arithmetic generation step it uses the restriction
and distant band comparisons, the rational prime number theorem
and compact group arguments. Denote the stationary subgroup
by $L_*$, to distinguish it from the stabilizer $J_Y$.
It projects onto $\Gamma$ by Chebotarev. We replace the non-CM
cuspidal calculation. With $c_2$ the second trace moment on
$\gamma(L_*\cap J_Y)$ as on p.~25, the test
$d_Y1_{J_Y}(2\Re\gamma)^2$ gives
\[
    \sum_{\log Nw\le T}'\frac{\log Nw}{Nw}
                  \frac{a_w^2}{Nw}=c_2 T+o(T).
\]
Indeed the degree-one terms are the actual test and the higher
degrees have bounded total weight. For the normalized local
matrix $U_w$ the trace square is
$1+\tr(\operatorname{Sym}^2 U_w)$, by determinant one.
Consequently $c_2$ is the limit as $\varepsilon\downarrow0$
of $-\varepsilon Z'(1+\varepsilon)/Z(1+\varepsilon)$ for
\[
 Z(u)=\zeta_Y^S(u)L^S(u,\operatorname{Sym}^2 U_{A/Y}).
\]
This follows by partial summation, since the higher prime powers
cost $O(\varepsilon)$ by bounded normalized eigenvalues.
Lemma~\ref{lem:primitive} gives a simple pole of $Z$ at one.
Thus $c_2=1$.

This suffices for the rest of the subgroup argument on
pp.~25--26. The split trace congruence modulo three gives
infinite order, and the nonzero trace tests on each finite
stabilizer label use the scalar commutant over $L$ for a
non-CM curve. If this infinite image were proper, it would
lie in the normalizer of a circle. The identity fibre lies
in that circle by the split trace test, since every element
of the other component has trace zero. Each remaining fibre
of the stabilizer has a nonzero-trace lift, so each also lies
in the circle. The closed infinite image would then be the
whole circle, giving $c_2=2$, a contradiction. The exclusion of diagonal
identifications uses degree-one places of $L$ and the isogeny
theorem over $L$. For CM use instead the calculation on p.~26
with the CM character over $L$. Each nonzero power has nontrivial
angular type and gives zero prime mean. Hence the split trace
law is atomless with the arcsine distribution, and the finite
label records the action on $M$. The remaining phase generation,
passage to fixed windows and interpolation on pp.~26--27 use
precisely these subgroup conclusions. In particular simultaneous
split windows with all normalized traces in a fixed nonempty
open interval inside $(-2,2)$ have positive limiting weight
because there is one independent trace per geometric class, just one
for CM. This uses the identity fibre of $L$.
\end{proof}

Thus \cite[Proposition~4.1 and Lemma~4.2]{Chandler} apply on
$\R\times K_Y$. The bi-invariant metric there is obtained from
the finite coordinate and the operator norm. All rows at a
prime use one evaluation. The packet argument pulls back by
powers of the displayed step and uses the rank formula just
proved. The wave estimates apply to any fixed finite-dimensional
two-sided translation space of continuous real mean-zero tests.

\subsection{Returns with a character}\label{subsec:returns}
Take $(A,Y)=(E,B)$, put $K=K_B$, $J=J_B$ and let $J_0$
fix $P$ pointwise through the finite label. Restriction of that
label gives $\pi:J\to H$ with kernel $J_0$, since $P/B$
is Galois. Thus $[K:J]=n$ and $[K:J_0]=D$. Without CM the map
$(\gamma,\pi):J\to\mathrm{Sp}(1)\times H$ is onto since the finite
labels cover $H$ and the identity component, contained in $J_0$,
has a free quaternion factor at $o$.
No product decomposition of $K$ is asserted.

For $p\notin S$ define
\begin{equation}\label{eq:twistedcycles}
 c_{\chi,p,j}=\sum_{\substack{w\mid p\\ f_w\mid j}}
 2f_w\cos((j/f_w)\theta_w)\,\chi(\sigma_w)^{j/f_w},
 \qquad W_{p,j}=p^{-j/2}\log p.
\end{equation}
Then $W_{p,j} c_{\chi,p,j}$ is the coefficient at $j\log p$
in $-L_\chi'/L_\chi(1+z)$, with exponential $e^{-zj\log p}$.
This follows by expanding the Euler factors, since
$\log Nw=f_w\log p$. Write $U_\chi(k)=\chi(\pi(k))\gamma(k)$
on $J$ in the two-dimensional complex realization of the
quaternions, and extend by zero to $K$.
For $C=l^{-1}\Phi_v^j l$ one has
\begin{equation}\label{eq:angularreturn}
 \int_{K^2}\tr\big(U_\chi(k)^*U_\chi(kC)\big)\,dk\,dl
       =n^{-2}c_{\chi,p,j}.
\end{equation}
Indeed integration in $k$ gives $n^{-1}\tr U_\chi(C)$.
The embedding $lo$ is uniform. A column $lo$ over $w$ returns
exactly for $f_w\mid j$, and there are $f_w$ possible starts.
If $\tau$ is the finite label of $l$, then on a return
$\tau^{-1}f_v^{f_w}\tau$ restricts to $\sigma_w$ on $P$
because it is arithmetic Frobenius at a place over $w$, independent
of that choice since $H$ is abelian. Its $(j/f_w)$-th power
gives the finite part of $C$ on $P$. Conjugating the quaternion
entry preserves its real part. This proves
\eqref{eq:angularreturn} for every evaluation, including when
$B/\Q$ is not normal. In particular the label convention gives
$\chi(\sigma_w)$ on the upward return.

For intervals $I,I'$ put
$L_{p,j}(I,I')=|I\cap(I'-j\log p)|$. We also use the following
formulas for any of the field problems, with the trivial
character and $B,n$ replaced by $Y,d_Y$.
\begin{proposition}\label{prop:rectangles}
For bounded intervals in either order,
\begin{align*}
 -\sum_{p,j\ge1}' W_{p,j}
 \big(c_{\chi,p,j}L_{p,j}(I,I')
  +\overline{c_{\chi,p,j}}L_{p,j}(I',I)\big)
 =r_\chi |I||I'|+O(1+\min(|I|,|I'|)).
\end{align*}
The estimate allows reversing the lags, one further prime
deletion and weights $1+O(1/p)$. For disjoint sufficiently
short intervals, $I$ first, the forward sum is bounded.
In the untwisted case replacing each $2\cos\theta$ at the
return angle by
\[
 \mathbb E\big[u(X)v(X\cos\theta+X'\sin\theta)\big],
 \qquad X,X'\ \text{independent }N(0,2),
\]
changes that short sum by $O(e^{-b_0^2/8})$ for arbitrary
probability mixtures $u,v$ of symmetric clippings at radii
at least $b_0$.
\end{proposition}

\begin{proof}
For short intervals the proof of \cite[Lemma~5.1]{Chandler}
through (5.1) uses the preceding wave estimates and the
rational scalar subtraction of \cite[(11.7)--(11.10)]{OAIRH}.
The real and imaginary parts of entries of $U_\chi$ belong to
a fixed finite-dimensional two-sided translation space
because they are matrix coefficients of the representation induced
from $J$, using the identity coset on both sides. They have
mean zero by the simultaneous scalar $-1$ over the identity.
Thus (5.1) applies, and summing the entry tests gives
\eqref{eq:angularreturn}. For the clipped estimate use the
field calculation of that lemma with a common Gaussian vector
in $\R^4$. The two inner products at a return have variance
two and covariance $2\Re\gamma(C)$. After dividing by the
length of the vector the clipped bound in (5.1) is uniform.
The difference is supported on lengths exceeding $b_0$, and
the restoring factor is the squared length. Its expectation
on this tail is $O(e^{-b_0^2/8})$. This argument only requires
the untwisted field group.

For the long intervals we use the argument of
\cite[Proposition~5.2]{Chandler}, now with the coefficients
\eqref{eq:twistedcycles}. With all primes restored by the
primitive logarithmic derivative, put
\[
 T(x)=-\sum_{p,j\ge1} W_{p,j}c_{\chi,p,j}(x-j\log p)_+
 \quad(x\ge0),\qquad T(-x)=\overline{T(x)}.
\]
Its positive half-line Laplace transform is
$(L_\chi'/L_\chi)(1+z)/z^2$ for $\Re z>1/2$.
By Lemma~\ref{lem:primitive} the Hadamard product has genus
at most one and its off-centre zeros $1+i\tau$ satisfy
$\sum_{\tau\ne0}|\tau|^{-2}<\infty$ with multiplicities.
After removing the central zero, each regularized zero term
inverts to $(e^{i\tau x}-1)/(i\tau)^2$. The gamma derivative
after subtraction of its constant similarly gives a bounded
sum of multiples of $(1-e^{-mx})/m^2$, $m\ge1$. These series
converge absolutely and uniformly on $x\ge0$, justifying
inversion by uniqueness. Thus for some complex $c$,
\[
 T(x)=r_\chi x^2/2+(\Re c)|x|+i(\Im c)x+O(1).
\]
For $I=(a,b)$ and $I'=(c',d')$ the difference
$T(d'-a)-T(c'-a)-T(d'-b)+T(c'-b)$ gives the two lags. The absolute-value term costs at most
$2|\Re c|\,|I\cap I'|$. Reversal follows by conjugation.
The normalized local bound gives $|c_{\chi,p,j}|\le2n$ even
at the restored primes. One deletion costs at most
$4n\min(|I|,|I'|)\log p/(\sqrt p-1)$, summable with the extra
factor $1/p$. For the clipped short estimate the same
modifications are allowed by the uniform bound in (5.1).
\end{proof}

\subsection{The upper rank comparison}\label{subsec:upper}
\begin{proposition}\label{prop:analyticupper}
For each of the listed field problems,
\[
 \rk A(Y)\le\ord_{s=1} L(A/Y,s).
\]
Consequently $\rk E(P)\le\sum_{\chi\in\widehat H}r_\chi$,
and for every real character the multiplicity in
$E(P)\otimes_{\Z}\C$ is at most $r_\chi$.
\end{proposition}
\begin{proof}
We use the field proof of \cite[Proposition~6.1]{Chandler}
separately for each pair, including $Y=P$. In particular we
do not treat $P/\Q$ as abelian. Write $m=\rk A(Y)$ and
$r_Y=\ord_{s=1}L(A/Y,s)$. The case $m=0$ follows from
holomorphy. We specify the inputs to that comparison for $m>0$.

In \cite[\S\S6.1--6.3]{Chandler} use all $d_Y$ conjugate
lattices formed from lifts of a basis modulo torsion, with
the same division multiplier on each. The fixed normal base
contains the conjugates, the indicated torsion and the
dyadic semistable extensions, obtained locally and then by
approximation and normal closure. The common field also
includes the division and frame data of every row and the
indicated roots of units. Conjugation permutes the list and
an embedding stabilizer fixes its point lattice pointwise.
Thus the normality and root discriminant estimates there
apply to the auxiliary field. Unit balancing uses the
weighted average over the embeddings. The sign masks in
the activation and clock arguments use only the permutation
$b\mapsto f_v^j b$ at a crossing of order $j$, so
for each output $a$ there is exactly one input $b$ for
each $v$. This is the partition needed before joining
minima. The number of masks is fixed independently of
the growing auxiliary field.

For \cite[\S6.4]{Chandler} use Lemma~\ref{lem:primelaw}
with the fixed normal field enlarged as needed. Take the
angle tolerance near zero fixed before choosing the split
interpolation windows and then let it decrease. Likewise
for \cite[\S6.7]{Chandler}, for each fixed band length $L_0$
choose a split rational prime $p_*$ with $\log p_*>20L_0$
and all normalized traces smaller in absolute value than
$e^{-L_0}$. Neither use requires a shrinking-window theorem.

Use the fixed-prime law and section minimum of
\cite[\S\S6.5--6.6]{Chandler}, with the full set of rational
primes outside the exclusions. The distinguished row has
fraction $1/d_Y$. Conditional on that row the evaluation
over $w$ has weight $f_w/d_Y$ at an unramified prime.
It is active again at lag $j$ exactly for $f_w\mid j$.
The joint fraction is therefore
$f_w1_{f_w\mid j}/d_Y^2$. On successive visits the velocity
satisfies the recurrence with characteristic polynomial
$T^2-2\cos\theta_w\,T+1$, by the return Frobenius above.
These are exactly the activity and recurrence inputs there.
The full square comparison multiplies by $d_Y^2$, leaving
the coefficient $f_w$ in \eqref{eq:twistedcycles}.

Specifically, the two gain bounds in \cite[\S6.8]{Chandler}
(equation (6.3) and the bound on $NW_j$ before averaging)
give, with the scales of its \S6.7 and a fixed positive integer $\lambda$,
\[
 2me^{-m/\lambda}(1+p_*^{-1})-o(1)
 \le (1+5/N)\big(m A_\lambda+\mathbb E Q_Y+o(1)\big),
 \qquad A_\lambda=\tfrac{\lambda}{2}(e^{2/\lambda}-1).
\]
Here $N$ is the number of updates, tending to infinity,
and $Q_Y$ is the prime term of that comparison. The averaging
in \S6.8 uses the clipped estimate of
Proposition~\ref{prop:rectangles} for first powers, where
only degree-one places occur. Higher powers use the
recurrence and marginal bounds. In particular at zero trace
the independent shift by one full return cancels odd lags.
The rational scalar subtraction is unchanged. The linear
correlation uses the profile
$(1_I+p_*^{-1}1_{I-2\log p_*})/L_0$ with $|I|=L_0$.
Applying Proposition~\ref{prop:rectangles} to its four pairs
of intervals gives $\mathbb E Q_Y=r_Y(1+p_*^{-1})^2+o(1)$
by the final calculation on p.~57. Thus
$2me^{-m/\lambda}\le mA_\lambda+r_Y$ as $L_0\to\infty$.
Sending $\lambda$ to infinity through the integers proves the inequality.

Finally use \eqref{eq:fullproduct}. For a real $\chi$ the
twisting isomorphism over $P$ identifies the $\chi$-space
with $(E^\chi(P)\otimes_{\Z}\C)^H=E^\chi(B)\otimes_{\Z}\C$
by finite averaging. Apply the field inequality to this twist.
\end{proof}

\section{From local coefficients to directions on the full group}\label{sec:directions}

We use the right action $R_k f(x)=f(xk^{-1})$, convolution with
Haar probability, and $f^*(x)=f(x^{-1})$ for real functions.
Write $\Hh$ for the quaternions, with
$\langle z,w\rangle=\Re(\bar z w)$. We need two types of directions.
In each field calculation for $(A,Y)$ temporarily denote the
curve by $E$ and put $P=B=Y$, $n=D=[Y:\Q]$, $K=K_Y$, $J=J_Y$.
Write $r$ for its central order. This includes a quadratic twist
when used for a real character. In the character
calculation we keep the notation of \S\ref{subsec:returns}.

\begin{proposition}\label{prop:axes}
The direction construction of \cite[\S7]{Chandler} gives the following
lists, with its simultaneous vertical and horizontal realizations.
The ambient space $W$ is a finite dimensional real inner product
space with commuting left quaternion and right $K$ actions, isometric
for unit scalars and for $K$.
\begin{enumerate}[label=(\roman*)]
\item In the field case there are $r$ real orthonormal vectors $\xi_i$
such that $\xi_i k=\gamma(k)\xi_i$ for $k\in J$.
\item For a nonreal $\chi$ there are $r_\chi$ vectors $\xi_i$ in a
left quaternionic, right $J$-invariant subspace on which $J$ acts
through $(\gamma,\pi)$. Using $a$ for the action of $(1,a)$, we have for $k\in J$ and $a,a'\in H$
\[
 \xi_i k=\gamma(k)\big(\xi_i\pi(k)\big),\qquad
 \langle \xi_i a,\xi_j a'\rangle=\delta_{ij}\Re\chi(a(a')^{-1}).
\]
\end{enumerate}
\end{proposition}

We prove the proposition in the following steps. We take the
corresponding list empty at order zero.

\subsection{The energy of coefficients supported on a subgroup}

For any open subgroup $U$ of $K$ let
\[
  I_U f=[K:U]\,1_U f
\]
denote scaled extension by zero. It preserves convolution, involution
and translation by members of $U$. Indeed at $x\in U$ the convolution
integral over $K$ has just $1/[K:U]$ times the mass of the same
integral over $U$, and at $x\notin U$ its integrand vanishes.
Pullback from a compact quotient also preserves these operations.
We keep $K$ in the comparisons, including translations by elements
outside $U$.

In the field case put $d=\dim_{\R}\operatorname{span}\gamma(J)$.
For $q$ in this span use
\[
 F_q=I_J\big(d\langle\gamma,q\rangle\big).
\]
In the character case, for $q=(q_a)_{a\in H}\in\Hh[H]$ use
\[
 F(q)(k)=4D\,1_J(k)\langle\gamma(k),q_{\pi(k)}\rangle .
\]
The two definitions use the same $K$ convention but the degrees
of the row spaces differ. The single-entry functions have mean
zero. The second moment of $\gamma$ is $I/d$ in the field case,
including the equal mixture of the two circles in orthogonal planes
when the endomorphisms do not split. In the character case the
conditional second moment at each label is $I/4$. Integrating the
two linear functions in a convolution gives
$F_q*F_v=F_{qv}$ and $F(q)*F(v)=F(qv)$, using the ordinary group
algebra product in the latter. The involution is quaternion
conjugation with inversion of the finite label.

Let $\mathcal A$ be the span of the double translates of the indicated
functions. It is a finite dimensional space of matrix coefficients
by induction from an open subgroup. It is closed under involution
and convolution on either side by integrable functions.
The quadratic form $\mathcal B$ of \cite[Lemma 7.1]{Chandler} on this
space is invariant under both translations and involution, and
\begin{align}
 \mathcal B(F_q)&=\tfrac d4 r|q|^2,\label{eq:fieldcost}\\
 \mathcal B(F(q))&=\sum_{\psi\in\widehat H}r_\psi
       \left\|\sum_a\psi(a)q_a\right\|^2.\label{eq:charcost}
\end{align}
The norm in the last line is the Hermitian norm on the four
complex coordinates. Here is the verification of the change in
Lemma 7.1. In its averaged quadratic term on p.~58, fix the
rational prime, evaluation and lag $j$. Write $C=l^{-1}\Phi_v^j l$.
Both supports can meet only for $C\in J$. In the field case the
integral over $k$ is then $dn|q|^2\Re\gamma(C)$. The average over
$l$ gives $(d/2)|q|^2c_{1,p,j}$ by counting starts on returning
cycles. In the character case first fix $lJ$ and average over the
remaining right $J$-translation of $l$. This conjugates $\gamma(C)$
by a uniform unit quaternion and leaves $\pi(C)$ fixed by
commutativity of $H$. Integration in $k$ and this averaging give
\[
 4D\Re\gamma(C)\sum_{a\in H}\langle q_a,q_{a\pi(C)}\rangle .
\]
In particular there is no conditioning on the splitting of $p$.
Averaging over $lJ$ gives a factor $f_w/n$ per returning place.
Finite Fourier inversion of the autocorrelation supplies $1/h$,
and the answer is
\[
 2\sum_{\psi\in\widehat H}\Re c_{\psi,p,j}
         \left\|\sum_a\psi(a)q_a\right\|^2 .
\]
We used one and the same array on both sides, so inverting the
finite label does not change the answer.

For clarity, use these calculations with the same real time function
$u=\sum_I s_I1_I/|I|$ on both entries, $|I|\ge1$. The forward
integral is half the sum over both orientations. By
Proposition~\ref{prop:rectangles}, the signed quadratic term $S$
of that proof on $u f$ equals the corresponding right side of
\eqref{eq:fieldcost} or \eqref{eq:charcost} times $(\int u)^2$,
up to $O_f((\sum_I |s_I|/\sqrt{|I|})^2)$. The same bound holds on
each double translate. This is the only prime evaluation needed
there. Indeed the short-wave comparison on pp.~57--58 takes
place on the finite dimensional span enlarged by constants and
pairwise products. The scalar part is constant on all of $K$.
Nonnegativity of the energy gives $S(X)\ge -C\Delta_X^2$ for the
signed sum $X=\sum_I f_I1_I/|I|$, with
$\Delta_X=\sum_I\|f_I\|_\infty/\sqrt{|I|}$. Applying the resulting
polarized inequality to differences of normalized long intervals
on a basis of translates gives the common bilinear limit of p.~59.
The comparison with an opposite long wave uses every member of
$\mathcal A$ with either sign, available by adding a constant
majorant on $K$. Thus the two-sided energy estimate of that lemma
holds on the full translate space, even though we evaluated it
only on the indicated coefficients.

\subsection{The pair of embeddings in the split CM case}

Use the ordinary $F_q$ when $d=4$. If $d=2$, the imaginary
quadratic endomorphism field $M$ is contained in $B$, which in
this application is CM. Write $B^+$ for its totally real subfield
of index two. The two embeddings $o,co$ above the distinguished
embedding of $B^+$ are interchanged by complex conjugation $c$.
Let $K_0$ fix that embedding of $B^+$, so $[K_0:J]=2$ and
$[K:K_0]=n/2$. In particular $J$ is normal in $K_0$. The
two Hecke factors have equal central orders by complex conjugation,
so $r$ is even.

Here we give the local version of \cite[\S7.2]{Chandler}.
The two conjugate curves are isogenous over the algebraic closure
by complex multiplication (their period lattices are homothetic
up to commensurability). Choose an isogeny
$\phi:E^{co}\to E$ of degree $a_0$. Then
$\phi\,{}^c\phi=[a_0]$ since its differential in conjugate bases
is positive real and its degree is $a_0^2$. Identify the two
frames by $\phi/\sqrt{a_0}$. In the Hom equation
\cite[(2.2)]{Chandler} both $\phi$ and ${}^c\phi$ now have scalar
coordinate $\sqrt{a_0}$. Thus a lift of $c$ exchanges the frames
with equal entries in $\mathbf j\,\mathrm U(1)$ and squares on
the pair to $-I$. If the two entries over $J$ are $z,w$, their
ratio belongs to a finite subgroup $\Delta$ of the circle, being
determined by the finite component in the same equation. For
fixed ratio, $z$ is Haar uniform because the connected circle
acts on both entries.

If $\Delta=1$, read the common entry on the diagonal or the
exchanging coset as $\gamma'$ on $K_0$. This is a homomorphism
onto the normalizer of the circle. Use
$I_{K_0}(4\langle\gamma',q\rangle)$. For complex $q$ this is
exactly $F_q$, since $4[K:K_0]=2n$. The missing two real
coordinates are translates. Invariance of the quadratic form
under both right circle multiplication and right $\mathbf j$
makes it scalar on $\Hh$ (a symmetric left quaternion multiplier
is real). Its value is $(r/2)|q|^2$.

If $\Delta\ne1$, change the second frame by $\mathbf j$. The
representation $T$ of $K_0$ on the two frames now has diagonal
image $(z,\zeta\bar z)$, $\zeta\in\Delta$, on $J$, and its other
coset is antidiagonal. Put
\[
 G_X=I_{K_0}\big(4\Re\tr(T^*X)\big),\qquad X\in M_2(\C).
\]
For the diagonal entries the mixed moments vanish by averaging
$z^2$ and $\zeta$ respectively. The antidiagonal coset gives the
same result. Each real coordinate has second moment $1/4$
including its coset mass in $K_0$. Thus $G_X*G_Y=G_{XY}$,
$G_X^*=G_{X^*}$ and $R_kG_X=G_{XT(k)}$ on $K_0$. For complex
$q$, $G_{qE_{11}}=F_q$. Left and right translations give every
entry. The diagonal image contains all scalar matrices $\eta I$
with $\eta^2\in\Delta$, hence a nonreal one. The operator of the
invariant quadratic form is therefore complex linear. The two
diagonal circle actions separate the four matrix units, and the
exchanges act transitively on them. By \eqref{eq:fieldcost},
\[
            \mathcal B(G_X)=(r/2)\tr(X^*X).
\]
In particular neither case incurs a further factor $[K:K_0]$.

\subsection{The complex character block}

For $\chi\ne\bar\chi$ let $e=e_\chi+e_{\bar\chi}$ in $\R[H]$,
where $e_\chi=h^{-1}\sum_a\overline{\chi(a)}[a]$.
Evaluation at $\chi$ identifies $e\Hh[H]$ with $M_2(\C)$
using complexification of
\[
 \iota(z+w\mathbf j)=
 \begin{pmatrix}z&w\\-\bar w&\bar z\end{pmatrix}.
\]
The quaternion units are a complex orthonormal basis for the
normalized Hilbert--Schmidt inner product. With
$\tau=\tr/2$, \eqref{eq:charcost} gives $2r_\chi\tau(X^*X)$
on this block because the two Fourier vectors are coordinatewise
conjugate and $r_\chi=r_{\bar\chi}$. For $k\in J$ right translation
on the evaluated complex block acts by right multiplication by
$\iota(\gamma(k))\chi(\pi(k))$. Indeed the coefficient on label
$a$ becomes $q_{a\pi(k)^{-1}}\gamma(k)$ before evaluation.
In particular, for each $a\in H$ choose a lift of $(1,a)$.
These lifts need satisfy the group law only modulo the kernel of
$(\gamma,\pi)$.

\subsection{Realization and multiplicities}

We spell out how the direction argument of \cite[\S\S7.3--7.6]{Chandler}
is used. In the next table $U$ is the subgroup denoted by $P$ in
that argument, $\gamma_0$ its scalar map, and $b$ the multiplier
of the squared norm on the coefficient algebra. In the matrix
cases the quaternion subalgebra is given by $\iota$.
\[
\begin{array}{c|c|c|c}
 \text{coefficients} & b & U & \gamma_0\\ \hline
 d=4 & r & J & \gamma\\
 d=2,\ \Delta=1 & r/2 & K_0 & \gamma'\\
 d=2,\ \Delta\ne1 & r & \ker(\det T|_J)&\gamma|_U\\
 e\Hh[H] & 2r_\chi & J_0 & \gamma|_{J_0}
\end{array}
\]
Each $U$ is open of finite index, and $b$ is a positive integer
whenever the list is needed. In the last two cases $b/2$ is an
integer too. In each row the coefficient of $q$ translated by
$k\in U$ is the coefficient of $q\gamma_0(k)$. The connected
scalar group has a continuous homomorphic section in the identity
component. Indeed in the non-CM case vary the quaternion of the
distinguished isogeny class, leaving the others fixed, and in
the CM case vary the common circle. The normalized Hom matrices
at the identity are real in the first case and complex in the
second. These choices respect the Hom equation \cite[(2.2)]{Chandler}.

In this use of the construction, the volume comparison and the
Gram space use all of $K$. The ordinary scalar placements use
the open subgroup $U$, and the paired tests use lifts with finite
scalar image. Passage to a quotient in the multiplicity argument
will take place only on the span for the relevant subgroup.
The part of the construction we import ends just before the
multiplicity argument in the proof of \cite[Proposition 7.3]{Chandler}.
It produces a real space $V$ of dimension $m_0=4b$ inside
$W=\Hh(VK)$, with its joint Gram realizations. On $V$ the
preimage of the connected scalar units acts on the right by
the corresponding scalars. In particular $\ker\gamma_0$ fixes
$V$. For the additional scalar translations $a$ in a matrix
block with scalar image $\eta(a)I$, the orthogonal action
has compressed trace
\begin{equation}\label{eq:compressed}
 \sum_{\ell=1}^{m_0}\langle v_\ell a,v_\ell\rangle
       =m_0\Re\eta(a)
\end{equation}
on any orthonormal basis of $V$. The action need not preserve
$V$ for this equation. We give details of the applicability of
these steps, since using a construction on a subgroup in place
of $K$ could change the rank.

\begin{enumerate}[label=(\alph*)]
\item The moment comparison of \cite[\S7.3, pp.~60--65]{Chandler}
uses the full translates in $\mathcal A$, a focus of its actual
Haar mass, and the two-sided bound of Lemma 7.1. Common translation
is isometric for $\mathcal B$ and reversal acts by star.
Products and elimination of moments inside a chosen block
use its convolution product. Scaled extension preserves that
product, including the identity of the block. The scalar shifts
still use the entire band over $K$. Hence the width of a matrix
diagonal $X$ is $b\tau(X)$ and the exponent of the complex
determinant is $b/2$. The comparison uses positivity of the
whole Hermitian array. No diagonal block has been replaced
by its scalar trace inside a positivity test.
\item In the ordinary chart and the extra tests of
\cite[\S7.4]{Chandler}, the placements use compact translations
in $U$ and then one additional lift per letter. Kernel lifts
leave the coefficient unchanged. The extra images in the
matrix rows are the finite sets $\{\eta I:\eta^2\in\Delta\}$
and $\chi(H)I$, respectively. Use the full preimage of the
scalar group under $T$ in $K_0$ in the former case and of
$\{1\}\times H$ under $(\gamma,\pi)$ in $J$ in the latter.
Both are compact groups. In particular the relative translation
$a'a^{-1}$ obtained by common right translation on pp.~73--74
is among the allowed lifts, even if the initially selected
representatives are not closed under multiplication.
For a list of such images write
$\eta_i=c_i+\mathrm i s_i$. The mean of the two outer products
of $(x_i\eta_i)$ and $(x_i\bar\eta_i)$ is the sum of those of
$(c_i x_i)$ and $(s_i x_i)$, in quaternion coordinates.
Thus the paired inequality of that subsection applies to the
actual lifts and their inverses. It needs scalar action on the
block and a common translation on each previously formed
relation. It requires no commutation of the lifts in $K$.
The extra finite choices preserve the bounded quadrature,
the anchor ranks and the common selections used there.
\item Consequently the ordinary grading and metric calculation
of \cite[\S\S7.5--7.6]{Chandler} uses the same parameter $b$,
including the number $4b$ of marks. In its last trace calculation
the two opposite tests give the real part of the scalar, hence
\eqref{eq:compressed} by (7.2) there. For the full Gram space
one keeps the constant pretranslations by all of $K$ as on p.~74.
Two compact sequences with the same limit can be translated
back into the preimage of the connected scalar group because
it is open. The section above factors the translated sequences
into connected and kernel parts. This is the duplicate test
of that proof, giving the continuous right action. Finitely
many cosets and finite dimensionality of the scalar span give
finite dimensionality. In particular the diagrams for the two
placements, obtained before the choice of axes on p.~74,
are retained for any fixed finite list of translates.
\end{enumerate}

For example, put $N=\ker(\gamma,\pi)$ in the character case.
For lifts $a,a'$ of pure finite labels and a member $k$ of $J_0$
the three operations in the proof of \cite[Proposition~7.3]{Chandler}
are summarized by
\[
\begin{aligned}
 \langle v a,w a'\rangle &=\langle v,w(a'a^{-1})\rangle,\\
 (\gamma,\pi)(k)&=(1,1)\ \Longrightarrow\ v k=v,\\
 W_J&=\Hh(VJ),\qquad x k'=x\quad (x\in W_J,\ k'\in N).
\end{aligned}
\]
Here $v,w\in V$. The second line is the kernel part of the
duplicate test, and the last follows by normality in $J$.
We finish the proof of Proposition~\ref{prop:axes}. In the first
and last rows of the table use $W_J=\Hh(VJ)$.
In the first row the kernel of $\gamma$ fixes this space by
normality in $J$. The full unit quaternions act on the right,
or in the nonsplit CM case the normalizer acts with the circle
acting by its usual real two-dimensional representation on each
summand. Indeed, in the latter case translating by the other
coset reverses that circle. The other coset supplies a unit
squaring to $-1$ and conjugating the circle by inversion. In
both cases this gives a right quaternion module commuting with
the left one. For the full unit group the real linear relations
between its scalars hold on $V$ and then on all its translates
by conjugation. A quaternion bimodule is $\Hh\otimes_{\R} U_1$,
where $U_1$ is the subspace on which left and right scalar actions
agree, by $\Hh\otimes\Hh^{\mathrm{op}}\simeq M_4(\R)$.
Thus $\dim_{\R} U_1\ge m_0/4=r$.

In the last row the joint kernel of $(\gamma,\pi)$ fixes $W_J$
for the same reason. The two factors now commute on $W_J$.
The real linear relations of the connected quaternion units on
$V$ therefore hold also on every finite-factor translate of $V$,
and on their left quaternionic span.
The projection onto the pair $\chi,\bar\chi$ is
\[
             \frac2h\sum_{a\in H}\Re\chi(a)[a].
\]
Its compressed trace on $V$ is $m_0$ by \eqref{eq:compressed}
and $\chi^2\ne1$. An orthogonal projection with this trace
fixes $V$ pointwise, hence it fixes $W_J$ by commutation.
In the quaternion decomposition, $\dim_{\R}U_1\ge 2r_\chi$,
and $a$ acts there as $\Re\chi(a)+S\Im\chi(a)$ for an orthogonal
complex structure $S$. Take $r_\chi$ orthonormal complex axes
in $U_1$. Their real unit vectors have the asserted Gram law.

For the two remaining rows use $W_0=\Hh(V K_0)$. In the common
entry case right multiplication by $\mathbf i$ is defined on this
space since the kernel of $\gamma'$ is normal in $K_0$ and the
exchange inverts the circle. Write $L_i,R_i$ for the left and
right complex structures. Left multiplication by $\mathbf j$
exchanges the two eigenspaces of $-L_i R_i$. The positive one
has dimension at least $m_0/2=r$, and on it the actions of
$J$ and its first entry agree.

In the remaining matrix case $\ker T$ fixes $W_0$, since it lies
in $\ker\gamma_0$ and is normal in $K_0$. The scalar group
$C_0=\{\eta:\eta^2\in\Delta\}$ acts through its conjugate pair
of natural characters. Indeed apply \eqref{eq:compressed} to
the projection $(2/|C_0|)\sum_{\eta\in C_0}\Re\eta\,[\eta I]$,
using $\sum_{\eta\in C_0}\eta^2=0$ and centrality on $W_0$.
Write $S$ for its complex structure and $R_i$ for the action of
$\operatorname{diag}(i,-i)$. The determinant-one circle acts
by $\cos t+R_i\sin t$ since the exchange reverses that circle.
The involutions $-L_i S,-R_i S$ commute. Left multiplication by
$\mathbf j$ reverses just the first and the right exchange just
the second. Their simultaneous positive space has dimension
at least $m_0/4=r$. A diagonal element is a scalar times
$\operatorname{diag}(z,\bar z)$, $|z|=1$, so on this space it
acts by its first entry on the left. This proves the proposition.
In particular the normality used in the last two arguments is
only inside $K_0$. The resulting vectors still belong to $W$
with all its $K$-translations.

\section{Crossings at individual places and descent}\label{sec:cross-descent}

There are two different indices in the passage from directions to points.
A row specifies an embedding of the extension over the ground curve.
A local summand specifies a place at which the row is evaluated.
We will need the action on rows \emph{on each summand}, even when
different summands at the same rational prime give different permutations.
Below a row is indexed by $a\in H$ and a summand by a place
$w$ of $B$. The part $\Omega_a$ is the phase mask for row $a$.

We follow \cite[\S\S8--10]{Chandler}. We use its field and character
arguments together and specify the changes below. In particular, we
use the proofs of the comparison statements there with the hypotheses
on the restriction system and the directions verified here. The
number-field conclusions of its Theorems A and B alone would not
give these comparisons.

\subsection{Data and normalization}

In the character calculation let $P/B$ have cyclic group $H$, write
$n=[B:\Q]$, $h=|H|$, $D=nh$, and take a nonreal character $\chi$ of $H$.
In the field calculation for $(A,Y)$ we locally write $E=A$,
$B=P=Y$, $n=D=[Y:\Q]$, $H=\{1\}$, $h=1$, $\chi=1$.
This includes $A=E^\chi$ over the original $B$ for a sign character,
with the twist made before adopting the local notation. Use a model and the two Weierstrass pencils over $B$.
Fix a normal auxiliary field over $\Q$ containing the labels, as in
\cite[\S2]{Chandler}. Write $J$ for the stabilizer of the distinguished
embedding of $B$ in the compact group $K$. On $J$ write $\pi(k)$ for
restriction of its finite component to $P$, with kernel $J_0$, and
$\gamma(k)$ for its unit quaternion on the distinguished curve.
All rows over the distinguished embedding of $B$ use this same
curve. Where there are repeated copies of the curve, choose identical
frames on them. The Hom equation \cite[(2.2)]{Chandler} for the
identity map then gives the same quaternion on each copy.

For an arithmetic label $g$ the finite component of the phase is
$g^{-1}$. Thus the part for arithmetic row $a\in H$ is
\[
 \Omega_a=\{k\in J:\pi(k)=a^{-1}\},\qquad
 \operatorname{Haar}_K(\Omega_a)=1/D .
\]
We use the whole compact group for translations. Neither $J$ nor
$J_0$ has to be normal in $K$. Only $J_0\triangleleft J$ is used.

Take the directions $\xi_i$ from the preceding construction, with
$i=1,\ldots,r_\chi$ in the character case and $i=1,\ldots,r$ in the
field case, where $r$ is the central order over $B$. We may omit an
empty list. Use one vertical direction $\xi_i$ and the horizontal
list with first marks
\[
 \zeta_{i,a}=\xi_i a^{-1},\qquad
 \langle\zeta_{i,a},\zeta_{j,b}\rangle
      =\delta_{ij}\Re\chi(a^{-1}b).
\]
Here the action on the right uses the finite factor of the representation
on the subspace constructed above. In the field case simply take
$\zeta_{i,1}=\xi_i$. Write $e_1,\ldots,e_4$ for the standard
quaternion units. Each individual quartet $e_j\zeta_{i,a}$ is real
orthonormal. At logarithmic frequency $x$ and phase $k\in\Omega_a$
the pairing of the vertical vector with this quartet is
\begin{equation}\label{eq:row-quartet}
 e^{x/2}\langle\xi_i k,e_j\zeta_{i,a}\rangle
     =e^{x/2}\langle\gamma(k),e_j\rangle .
\end{equation}
Indeed $\xi_i k=\gamma(k)\zeta_{i,a}$ on that part. No joint
orthogonality of distinct quartets is assumed.

\begin{lemma}\label{lem:row-crossing}
On each $\Omega_a$ the projected packet and cost comparisons of
\cite[Proposition 8.2]{Chandler} hold with mass $m=t\ell/D$ for a
box of physical thickness $t$ and logarithmic length $\ell$. The
vertical positions are common to all the rows for one axis.
Let $w\mid q$ be an unramified degree-one place of $B$ at a good
rational prime and let $\sigma_w\in H$ be arithmetic Frobenius in $P/B$.
On the summand at $w$, the downward crossing sends high row $a$ to
low row $\sigma_w a$, with both horizontal lists available as spectators.
\end{lemma}

\begin{proof}
Here and below use the common diagram construction, including local
reductions, of \cite[Proposition 8.1 and \S8.1]{Chandler}.
Its inputs at this step are the simultaneous diagonal condition,
the pairings on compact sets of translations and the unit circle
in the connected section. In particular a real multiple of a
pretranslated basic vector $v g$ is represented by a sum of
$n'$ copies each of $v c_\theta g$ and $v c_{-\theta}g$, with
$2n'\cos\theta$ the required coefficient and $c_\theta$ the
connected lift. This takes place before applying the common right
translation. Left units and the change to the curve $E$ use
\cite[Lemmas 12.17--12.18, pp.~785--791]{OAIBSD}.
Take the products for the entire finite list, retaining separate
copies through both placements, then project to rows. The proof
of \cite[\S8.1]{Chandler} works on the full label space up to
this projection. Common translation acts on the full space, and its
pullback of a mask at a crossing is again a mask. The change in
frequency multiplies the slope by $e^x$. These are the translation
and refinement properties used in that proof. With dependent marks,
the ordinary section comparison \cite[Proposition 9.14]{OAIRH}
inverts the positive marker block only and evaluates the resulting
Schur complement on the actual Gram matrix.

For clarity, the following are the inputs to the proof of
\cite[Proposition 8.2, pp.~78--81]{Chandler} after projection.
The part $\Omega_a$ is a union of whole finite labels. On a
profile supported there the maximal-rank rule gives, after dividing
out the marker multiplier, rank $m$ and evaluation rank $\min(s,m)$
at width $s\geq0$. The primal preimage used in that proof is the
whole space on the complementary mask, so both masks preserve it.
The comparison from the whole-box width to $m$ and the unshifted
grid estimates apply with normalization by the rank on $\Omega_a$.
In particular, the put at $m$ vanishes. For calibration, first sum
over the finite labels of $J$ at fixed angular coordinate. The
unrefined field calculation of \cite[(2.4), p.~20, and p.~80]{Chandler} gives the
mixed derivative there. Each refinement has the same two diagonal
densities, relative to its own mass. In the notation of that
calculation they are $\nu D_0,D_0$, where $\nu=e^x$. The mixed
density thus has norm at most $\sqrt{\nu}D_0$ by positivity.
Its average pairs with the unit $\gamma(k)$ to give exactly this
upper bound by \eqref{eq:row-quartet} and the unrefined calibration.
Here the ordinary mixed derivative concerns only the marker
variables and is independent of the appended horizontal list, so one
can sum before selecting a quartet. The average of the nonnegative
deficits is zero. Hence every
positive-mass refinement has the required mixed density
$\sqrt{\nu}\gamma(k)D_0$ almost everywhere. This also works for
circle-valued $\gamma$. The rectangle ranks, change of centers and
joined cost bounds now follow from the same pencil and width
comparisons there, with the same physical widths
\cite[Theorem 13.6(2)--(5), pp.~797--798]{OAIBSD}.
A finite union of the exceptional null sets suffices.

For the crossing choose a finer coefficient place $v$ over $w$.
Its arithmetic $q$-Frobenius $f_v$ fixes $B$ pointwise and
restricts to $\sigma_w$ on $P$, since $w$ has degree one and $H$ is
abelian. On the arithmetic labels the step of length $-\log q$
is $g\mapsto f_vg$ by \cite[(2.1)]{Chandler}. Let $u_l$ be the
inverse of the low arithmetic row label, so $u_l=(\sigma_w a)^{-1}$.
On this summand the low phase projector for $u_l$ pulled back through the crossing
is the high one for $u_l \sigma_w$. On point labels the identity is
\[
  (f_vg)^{-1}X=g^{-1}Y \quad\Longleftrightarrow\quad X=f_vY .
\]
The change of row leaves the evaluation place fixed. In particular
the central projection at $w$ commutes with the step. The vertical
maps of \cite[\S8.3]{Chandler} use the same pencil matrices and
centers before projection. They commute with the two masks and
intertwine the full crossing at every finite stage. Restrict that
square to the indicated projectors, tensor with \emph{both}
horizontal lists and make both horizontal changes on each side
before imposing the separate conditions. Only the vertical packet
is transported. Its origin is fixed by relabeling. This proves the
claimed square also in the limit, since projection contracts the
absolute rank and length errors and the parts have fixed positive
relative mass.
\end{proof}

\subsection{The common return and the local comparison}

Use dual bundles $L_b(c)$ of width $b$ with center $c\zeta_{i,a}$,
one for each indicated mark. At internal scale $k=l^2$ the form
is $b(Z-c\zeta_{i,a})^2$ with $Z=[l]z$. Write $J_X(t)$ for the
dual jet packet of depth $tk$ at the ordinary point $X$ in $z$,
as in \cite[Definition 15.3]{OAIBSD}. All generic cuts use their
saturated representatives. The relative gap from $U$ to $V$ is
$|U/(U\cap V)|/|U|$, measured by rank generically and length
on a local interval. In the ordinary section tests keep the cross
and auxiliary blocks fixed across each diagram and use multiplier
budgets trivial at the specified place, as in
\cite[Proposition 9.14]{OAIRH}. We use the primitive local
normalizations of \cite[\S8.1]{Chandler}, with the same scalars
on the entries of a pencil. Call a cut in $L_b(c)$ admissible at prime
$p$ and rate $\lambda$ if its rank fraction is at least $10^{-41}$,
its slope is at least $-\beta\lambda b$, $\beta=10^{-40}$, and
its relative gap to $J_O(10^{-8}b)$ through duration
$10^{-13}\lambda b$ at $p$ is at most $10^{-27}$.

\begin{proposition}\label{prop:placewise-return}
For each rational $0<\delta<1$ there is a fixed positive rational
width $W$ and a sequence of good primes $p$ split completely in
the fixed auxiliary normal field, with rates $\lambda\to\infty$
and integers $|c|\geq\lambda$ common to the whole list. For each
mark there is a cut of positive rank in $L_W(c)$ of slope at least
$-o(\lambda W)$ with relative gap $o(1)$ to $J_O(\delta W)$
through duration $\lambda W$ at $p$.

Fix one sufficiently late return and an integer $N>0$. There are
$0<\rho<10^{-4}$ and $q_0$ such that at every good rational prime
$q>q_0$, separately on every degree-one summand $w$ of $B$ over $q$,
the following holds. Take the saturated subbundles representing
any admissible cuts at widths $N,qN$
on the same axis $i$, in low row $\sigma_w a$ and high row $a$.
Through duration $\rho\log q$ their product has relative gap at
most $0.02$ to the kernel of shortening by
\begin{equation}\label{eq:place-bracket}
      (U_0 V_1^q-U_1 V_0^q)^{0.03Nk},
\end{equation}
where $U,V$ are copies of the same coordinate pencil, in that order,
for either of the two pencils.
\end{proposition}

\begin{proof}
We give the modifications to \cite[Proposition 9.1, pp.~82--91]{Chandler}.
The two inputs involving the second prime are the total duration
available for each specified pair of rows and the unaveraged length
for one specified place.

\paragraph{Summing the durations.}
On a local interval of duration $s$ at $q$ the length of a reduced
bundle of rank $d_0$ on its $w$-summand is
$s d_0 [B_w:\Q_q]/n$ by \cite[Corollary 5.55, (5.21)]{OAIRH}.
Refinement adds these weights. When using a generic intersection,
specialize the intersection itself before using this formula.
For $f\in H$ let $d_q(f)$ count degree-one places of $B$ over
$q$ with $\sigma_w=f$. Chebotarev for $P/B$ gives
\[
 \sum_{q\le X}d_q(f)\sim \frac{\operatorname{Li}(X)}{h}.
\]
Indeed primes of higher absolute residue degree contribute
$O_B(\sqrt X)$ to the prime-ideal count. With high and low frequency
bands $[v_i,v_i^+]$, $v_i^+=v_i e^{\ell_i}$, and thicknesses $t_i$,
$i=2,1$ respectively, take $\ell_1>\ell_2$, $t_1>t_2$. The available
duration divided by $v_2$ in \cite[(9.2)]{Chandler} for this pair
of rows is, as $v_2/v_1\to\infty$,
\begin{equation}\label{eq:place-density}
 (t_1-t_2)\!
 \sum_{v_2^+/v_1^+\le q\le v_2/v_1}
 \frac{d_q(f)\log q}{n q}
 \ \longrightarrow\
 \frac{(t_1-t_2)(\ell_1-\ell_2)}{D}
\end{equation}
by partial summation. The central summands at the same $q$ are
disjoint. The saturation loss for a fixed summation map is charged
before projecting, so its summable tail still bounds the total loss
\cite[Lemma 5.24]{OAIRH}. The finite torsion grid sectors are entire
orbits under module automorphisms, hence invariant under relabeling.

\paragraph{One receiving cut.}
In \cite[\S9.1, pp.~83--85]{Chandler} the lower rank estimate for
a neutral family receiving initial kernels uses crossing duration
only for the extra slot in the enlarged prefix test. For a low slot
of mass $m=t_1\ell_1/D$, \eqref{eq:place-density} supplies
$v_2(m-o(1))d_j$ on a saturated grade of rank $d_j$ as the high
log length and thickness shrink, with the frequency limit first.
This restores the extra slot term in the integrated substring
inequality. Both radix deletions are on whole intervals and the
prefix maps and the neutral tape are unchanged. Consequently the
lower rank bound for a stable fraction $\sigma$ at width $s$ is
$s\sigma$, including when only one high row is tested.

For the upper bound use one low slot in row $1$ for all high rows,
choosing $f=a^{-1}$ for high row $a$. At width $w_0$ take
$t_1=D(1+\epsilon)w_0/\ell_1$ as on p.~84 of that proof. By
Lemma~\ref{lem:row-crossing} every high origin uses this same low
origin. For each high slot the ratio of the available duration to
$w_0 v_2^+$ tends to
\[
 (1+\epsilon)e^{-\ell_2}
 (1-t_2/t_1)(1-\ell_2/\ell_1)>1+\epsilon/2
\]
for small $\epsilon>0$, sufficiently short high bands and then
large $w_0$. Thus the same low image works for each member of any
fixed finite test list. In the isogeny estimate of p.~84 the
missed rank $j$ satisfies
$\epsilon w_0v_2^+j/2\le C_{\rm high}+\operatorname{cost}(I)+o(1)$
for low image $I$, whose cost tends to zero as the low frequency
decreases at fixed $w_0$. The supported prefix has rank at most
$(1+\epsilon)s\sigma$. The neutral limit and intersection argument
there gives rank at most $s\sigma$ for the joint least receiver.
The individual receivers lie in it and have the same rank.
This gives the common comparison flag and \cite[(9.3)]{Chandler}
for every row on the axis.

\paragraph{First prime.}
Use the separating cut and the simultaneous packing of
\cite[\S\S9.2--9.4]{Chandler}, with $b_*=\ell/D$ in its (9.4).
Here the first prime splits completely, so the estimates use whole
intervals. The separating cut uses one period basis per complex pair
on a totally imaginary coefficient extension, with the conjugate
construction on its partner. The mean uses the local weights and
the termination argument sums squared norms over the finite set of
places. Neither uses a restriction on the signature of $B$.
The remaining inputs are the projected join bounds above,
the common flag and a fixed finite list of marks. In particular,
in the notation of \cite[\S\S9.2--9.3]{Chandler}, take the binary
cube of dimension $d=P_*^{100}$. For $s_0$ marks the
number of tuples of covering balls is at most
$\lceil\exp(P_*^{80})\rceil^{s_0}<2^{P_*^{100}}$
for large auxiliary parameter $P_*$. A single binary difference
thus works for every mark, even when marks are repeated.
The detection argument on the fixed curve over $B$ then gives
the stated common integer and the returns.

\paragraph{Second prime.}
Use \cite[\S9.5]{Chandler} on the specified summand, with its widths
$b=N,qN$ and thicknesses $t,0.9999t$. Normalize lengths by the duration
and by $1/n$ there. The rectangle exhaustion, packet projections and
the auxiliary cone estimate (9.5) of that paper use only the ranks
of specialized bundles in these units. In particular the local
replacement of a vertical jet has the same error there. For the
second grid test, refine $w$ to the places $v$ of a normal field
containing the grid. The low label $X$ and high label $Y$ satisfy
$X=f_vY$. Since the pencil is defined over $B$ and the residue
field at $w$ is $\mathbb F_q$, its value at $X$ is the $q$-th power
of that at $Y$ on reduction. In a unit chart the difference between
the low value and the $q$-th power of the high value belongs to the
sum of the low point ideal, the $q$-th power of the high point ideal
and $(q)$. This is exactly the ideal inclusion for the high determinant
on p.~90 of \cite{Chandler}. It is checked before further extension
at unramified levels. Both horizontal inputs are spectators for
the crossing, so the powered determinant estimate applies with the
two different marks. Sum over the finer places inside $w$.

In the relative comparison of \cite[\S9.6]{Chandler} the only
unnormalized error at the second prime is the excess kernel length
of the low arrow modulo the common receiver. With $D_1=10^{-13}\lambda$
and low slot $Y_N$ it is bounded by $2D_1 N|Y_N|$ on the whole
interval, hence by that amount on each part. Dividing by
$\rho\log q\,|Y_N|/n$ gives a loss at most
$2nD_1N/(\rho\log q)<10^{-6}$ eventually. The arrow is fixed
before $q$, independently of the admissible cuts. Thus the two
fractions inside the common ambient subbundle are at least
$0.000999$ and $0.000997$ in the units of that proof, while the
subbundle has fraction at most $0.001001$. Their overlap is at
least $0.000995$. After the determinant test and cancellation of
the common factor this gives a kernel fraction at least
$(0.000995-10^{-88})/0.001001>0.98$.
All choices are uniform over the finite list of rows and both
pencils. This proves the proposition.
\end{proof}

\subsection{Points, fields of definition and the row action}

\begin{proposition}\label{prop:lower-descent}
In the field case $\rk E(B)\ge r$. In the character case the
multiplicity of $\chi$ in $E(P)\otimes_\Z\C$ is at least $r_\chi$.
\end{proposition}

\begin{proof}
Let $s_0$ be the number of marks. Take $s_0>0$, use
$\delta=10^{-300}$ in Proposition~\ref{prop:placewise-return}
and fix a sufficiently late common return. Put $\mu_{i,a}=c\zeta_{i,a}$.

\paragraph{Geometric support.}
We use the proof of \cite[Lemma 10.1, pp.~91--94]{Chandler}
separately on each mark. Here are the inputs, including the parts
of the second-prime interval that it needs.
The modified slope argument in its \S10.1 uses only the first return,
the ordinary point and difference pencils and the diagram comparison
on the same mark. It gives admissible cuts $T_b$ at every sufficiently
large integer width $b$ and nonzero auxiliary cuts at unbounded
widths aligned with each fixed $T_b$ at depth
$e_b=\lfloor 10^{-5}b\rfloor$ eventually. Alignment means annihilation
of the product under diagonal shortening at that depth. These
constructions precede the choice of the second prime.

Fix large $N$ and then $\rho$ as in the proposition. On a degree-one
part $w$ with $\sigma_w=1$ use the same row twice. The calculation of
\cite[\S10.2]{Chandler} uses the two alignments at $N,qN$ and
\eqref{eq:place-bracket}, with the auxiliary width taken sufficiently
large \emph{after} $q$. It gives kernel fraction at least $0.98$
through $\rho\log q$ on the auxiliary cut for shortening by
\[
       (U_0U_1^q-U_1U_0^q)^{0.05Nk}.
\]
Indeed the bracket, the two diagonal ideals and the uniformizer
allow a surviving exponent less than
$0.03Nk+e_Nk+e_{qN}k/q+\lceil\rho k\rceil<0.05Nk$.
The same holds for the surviving saturated images under the fixed
shortenings of total width at most half the auxiliary width, by
the same powered-ideal argument. All these tests are on full
diagrams before passing to cuts.

For geometric support alone take $q$ split completely in the fixed
normal closure of $P$. Every part is then of the preceding kind,
and summing the lengths gives the whole-interval estimate. The
binary-form argument of \cite[\S10.3]{Chandler} requires only that
the sum of $(\log q)/q$ over these primes diverge, which follows
from Chebotarev. In detail, its bound for injectivity through the
first half of the auxiliary width would imply
\[
  2(\lambda+\|\mu_{i,a}\|^2)+C_E
       \ \ge\ \frac{2.92}{\lceil 4N/\rho\rceil^2}
                    \sum_{q\in\mathcal S}\frac{\log q}{q}
\]
for an arbitrary fixed finite list $\mathcal S$ of sufficiently
large such primes, on sending the auxiliary width to infinity.
Choose a list violating it. The first kernel and the aligned point
test there give a single geometric point $X_{i,a}$ with
$T_b\subset J_{X_{i,a}}(2e_b)$ at every large $b$ and with the
auxiliary cuts eventually in $J_{X_{i,a}}(4e_N)$.
In particular the points are fixed before testing further primes.

\paragraph{Descent.}
For one finite coordinate $\alpha$ of this point put
$e=[P(\alpha):P]$. Exclude ramification, denominators, the index
of a power basis after clearing denominators and the fixed bad
models and pencils. The origin already has the required field
of definition. Now take \emph{all} large degree-one $w$ of $B$
splitting in $P/B$. At each place $w'$ of $P$ above $w$ the
conditional weight inside $w$ is $1/h$. Each place $v'$ of
$P(\alpha)$ above $w'$ has further weight $f(v'/w')/e$.
If this last residue degree exceeds one, $\alpha^q-\alpha$ is
nonzero in the residue field since $\alpha$ generates that field
over $\mathbb F_q$. Thus the displayed prime-field multiplier is
a unit on the point jets at $v'$. The residual width exceeds the
fixed packet depth, so restriction is onto there and the dual
kernel vanishes on that summand, as in
\cite[Lemma 10.2]{Chandler}. Use the auxiliary width large
after $q$ as above. Each summand of the cut has the specified
weight by the local length formula. Hence at least $0.98he$
absolute degree-one places of $P(\alpha)$ lie over each such $w$.
This argument uses the fraction on $w$ as a whole and requires no
separate lower bound on each $w'$.

Every absolute degree-one place of $P$ away from the exceptions
lies over such a $w$, since $P/B$ is Galois. Conversely each such
$w$ gives $h$ degree-one places. Writing $\pi_1(L;x)$ for the
count of degree-one places of $L$ of norm at most $x$, we obtain
\[
  0.98e\,\pi_1(P;x)\leq\pi_1(P(\alpha);x)+O(1).
\]
Both counts are asymptotic to $\operatorname{Li}(x)$, so $e=1$.
Applying this to both coordinates gives $X_{i,a}\in E(P)$.
Restricting this count to rational primes split completely in
the normal closure would lose the comparison of leading constants.

\paragraph{Equivariance.}
For $a\in H$ choose arbitrarily large degree-one $w$ of $B$ with
$\sigma_w=a^{-1}$. Use low row $1$ and high row $a$. Suppose
$X_{i,1}\ne a^{-1}X_{i,a}$. One of the two pencils separates
these points, including when one is the origin. At every refinement
of $w$ the high value raised to the $q$-th power reduces to the value
at $a^{-1}X_{i,a}$. Thus outside finitely many rational primes the
bracket in \eqref{eq:place-bracket} is a unit on the product of the
two point jets on the entire $w$-summand. This uses $f_v|_P=\sigma_w$
at these refinements, without a choice of Frobenius on $P$ over
$\Q$. The packet comparison of \cite[\S10.1 and Lemma 10.4]{Chandler}
applies uniformly in the widths. After the shortening the two
widths remain at least $0.91N,0.91qN$, exceeding the two depths
$2e_N,2e_{qN}$. Restriction to the jets is onto, so the shortening
is injective on the reduced product of the two admissible cuts,
contradicting Proposition~\ref{prop:placewise-return}. We have
proved $X_{i,a}=aX_{i,1}$.

\paragraph{Relations.}
The integral relation estimate of \cite[Lemma 10.3]{Chandler}
uses the common families, simultaneous support, integral addition
on one curve and the Gram formula, all available here. In that
estimate the pole and coefficient bounds are maxima over the
finitely many conjugates of the fixed curve and pencils. No further
prime distribution enters. Thus every integral relation $v$ modulo
torsion satisfies
\[
 c^2\Big\|\sum_{i,a} v_{i,a}\zeta_{i,a}\Big\|^2
        \le 10s_0\beta\lambda\sum_{i,a}v_{i,a}^2 .
\]
It holds on the entire real kernel of the point map since the
kernel is defined over $\Q$. In the field case the Gram matrix
is the identity and $c^2\ge\lambda^2$ gives independence for
a sufficiently late return. In the character case the map from
$\Q[H]^{r_\chi}$ is equivariant. On each real regular block the
Gram operator is $(h/2)(e_\chi+e_{\bar\chi})$, where the two
idempotents are the usual complex character projections. This
follows from the entries $\Re\chi(a^{-1}b)$. Choose the return
with $c^2h/2>10s_0\beta\lambda$. Then the map is injective on the
sum of the real character planes. Complexifying gives at least
$r_\chi$ copies of each member of the pair, as asserted.
\end{proof}

\section{Passage to all representations}\label{sec:final}

\begin{proof}[Proof of Theorems~\ref{thm:cm} and~\ref{thm:eq}]
For a CM curve over a CM field the upper bound
of Proposition~\ref{prop:analyticupper} and the field lower bound
of Proposition~\ref{prop:lower-descent} agree. In particular the
case of order zero uses only the upper bound.

Now assume that $E$ has no complex multiplication. For any cyclic
$H\le G$ put $B=P^H$ and
$m_\chi=\dim_\C\operatorname{Hom}_H(\chi,V_P)$.
For $\chi^2=1$ the twist over $B$ identifies $m_\chi$ with
$\rk E^\chi(B)$, and its order with $r_\chi$.
Use the field arguments on this twist, including the trivial one.
For $\chi^2\ne1$ apply Proposition~\ref{prop:lower-descent}.
Thus $m_\chi\ge r_\chi$ in every case. By
Proposition~\ref{prop:analyticupper} and \eqref{eq:fullproduct},
\[
       \sum_{\chi\in\widehat H}m_\chi
       =\rk E(P)\le\ord_{s=1}L(E/P,s)
       =\sum_{\chi\in\widehat H} r_\chi .
\]
Hence $m_\chi=r_\chi$ for each character.

On the irreducible characters of $G$ take the difference between
analytic order and multiplicity and extend linearly to complex
class functions. This is well-defined since the completed
theorem of \cite{GoelGRH} applies individually and orders add
under direct sum. By induction of local factors as in
Lemma~\ref{lem:primitive} and Frobenius reciprocity the difference
vanishes on $\Ind_H^G\chi$ for every cyclic $H$ and $\chi$.
These characters span. Indeed a class function orthogonal to
all of them restricts to zero on every cyclic subgroup, and each
element belongs to one. This proves the equality over $F$. The
linear argument uses no fractional powers of $L$-functions.

Finally for $Y=P^A$ apply the equality to $\Ind_A^G\rho$.
The local induction calculation again identifies the finite
$L$-functions and supplies continuation over $Y$. Reciprocity
gives the multiplicity over $A$. Taking $P=F$ also completes
Theorem~\ref{thm:cm}.
\end{proof}

\section{Discussion}\label{sec:discussion}

Theorems~\ref{thm:cm} and~\ref{thm:eq} prove the Birch and Swinnerton-Dyer rank equality over every CM field and the equivariant multiplicity formula across nonabelian Galois towers over totally real and CM fields. Four concrete problems remain open beyond our theorems.

First, although Theorem~\ref{thm:cm} settles the untwisted CM case ($P=F$) over every CM field and \cite[Theorem~B]{Chandler} settles abelian extensions of $\Q$, our equivariant theorem assumes that $E$ has no complex multiplication:

\needspace{7\baselineskip}
\begin{conjecture}[Equivariant rank formula for CM elliptic curves]\label{conj:cm-eq}
\leavevmode\par\nobreak\noindent
Let $F$ be a number field, let $E/F$ be an elliptic curve with complex multiplication, and let $P/F$ be a finite Galois extension with group $G$. Then the Birch--Swinnerton-Dyer--Deligne--Gross multiplicity equality \cite[Conjecture~1.1]{DD},
\[
 \ord_{s=1} L(E/F,\rho,s) = \dim_\C \operatorname{Hom}_G(\rho, E(P)\otimes_\Z \C),
\]
holds for every finite-dimensional complex representation $\rho$ of $G$.
\end{conjecture}

On the analytic side, \cite[Theorem 3.1]{GoelGRH} already supplies continuation, functional equations, and critical-line zero location for CM curves with arbitrary finite-image twists over every number field $F$. Two structural steps remain in Section~\ref{sec:directions}: combining the split-CM embedding pair ($d=2$) with the character block $e\Hh[H]$, and extending the two-embedding stabilizer $K_0$ (with $[K_0:J]=2$) beyond cyclic fixed fields $B=P^H$ that are closed under complex conjugation.

Second, for non-CM curves, every local and global step in Sections~\ref{subsec:fieldsetup}--\ref{sec:cross-descent} works over an arbitrary number field $F$, because $d=4$ and $K_0$ never enters. We restrict $F$ and $R$ to be totally real or CM solely in Lemma~\ref{lem:primitive}, where we invoke potential automorphy via \cite[Theorem 3.1]{GoelGRH}:

\needspace{7\baselineskip}
\begin{conjecture}[Non-CM elliptic curves over arbitrary number fields]\label{conj:gen-field}
\leavevmode\par\nobreak\noindent
Let $F$ be an arbitrary number field, let $E/F$ be a non-CM elliptic curve, and let $P/F$ be a finite Galois extension with group $G$. Then the rank equality of Tate \cite{Tate} and its equivariant refinement \cite[Conjecture~1.1]{DD},
\[
 \ord_{s=1} L(E/F,\rho,s) = \dim_\C \operatorname{Hom}_G(\rho, E(P)\otimes_\Z \C),
\]
hold for every complex representation $\rho$ of $G$. Over every mixed-signature and non-CM totally imaginary number field $F$, this gives $\rk E(F) = \ord_{s=1} L(E/F,s)$.
\end{conjecture}

Once those analytic inputs extend to non-CM curves over general number fields, our restriction and degree-one descent proof carries through directly.

Third, when an abelian variety splits up to isogeny over $P$ into pairwise nonisogenous non-CM elliptic curves over $F$, Theorem~\ref{thm:eq} combines with \cite[Corollary 4.2]{GoelRank}, and over $\Q$, Chandler \cite{ChandlerGL} proved the rank conjecture for modular abelian varieties of $\mathrm{GL}_2$-type. For genuinely simple abelian varieties of higher dimension, both automorphy and the simultaneous frame of Section~\ref{sec:directions} remain open:

\needspace{6\baselineskip}
\begin{openquestion}[Higher-dimensional abelian varieties over CM fields]\label{oq:abelian}
\leavevmode\par\nobreak\noindent
Does the Birch and Swinnerton-Dyer rank equality \cite{Tate}, together with its equivariant Artin-twist refinement \cite[Conjecture~1.1]{DD}, hold for every simple abelian variety $A$ of dimension $g\ge 2$ over every totally real and CM field $F$?
\end{openquestion}

\needspace{10\baselineskip}
Finally, although finiteness of the Tate--Shafarevich group is proved in \cite{OAISha} and Theorems~\ref{thm:cm} and~\ref{thm:eq} fix the order of vanishing, our comparisons in Sections~\ref{sec:analytic} and~\ref{sec:cross-descent} capture only the leading quadratic growth rate $r_\chi |I||I'|$ in Proposition~\ref{prop:rectangles}:

\begin{openquestion}[Leading-coefficient and equivariant Tamagawa formulas]\label{oq:leading}
\leavevmode\par\nobreak\noindent
For an elliptic curve $E/F$ over a CM field $F$ and an Artin representation $\rho$ in the range of Theorem~\ref{thm:eq}, can we refine the arithmetic intersection method to determine the leading Taylor coefficient of $L(E/F,\rho,s)$ at $s=1$ in terms of periods, regulators, Tamagawa numbers, and the Tate--Shafarevich group?
\end{openquestion}

To recover the exact leading Taylor coefficient, and its equivariant refinement for nonabelian $G$, we would need sharp control of lower-order terms in the arithmetic degree beyond the asymptotic limits we use here.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}